\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{S^2}
\newcommand{\eps}{\varepsilon}
\newcommand{\lap}{\Delta_0}
\newcommand{\lapg}{\Delta_g}
\newcommand{\MB}{M_{\mathrm B}}
\newcommand{\artanh}{\operatorname{artanh}}

\title[An eternal Robinson--Trautman spacetime]{An eternal Robinson--Trautman spacetime\\ that is not Schwarzschild}
\author{Chris Ozols}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
In his 1989 list of open problems in mathematical relativity, R.~Bartnik asked for a proof that the Schwarzschild metric is the only solution of the vacuum Robinson--Trautman equations on $S^2\times\R$ with positive mass. We show that this is not so: for every $m>0$ there is a smooth solution, defined for all values of the retarded time, that is not Schwarzschild. It converges to Schwarzschild in the future, as all solutions do, and its Bondi mass is finite at every retarded time but tends to infinity in the past. We also show that this growth is unavoidable: a solution on an infinite past interval is Schwarzschild, or its Bondi mass grows at least exponentially in the past. The solution is obtained as a limit of solutions that start from spheres with increasingly narrow necks. Its existence and the fact that it is not Schwarzschild have been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Let $g_0$ be the round metric of curvature $1$ on $\Sph$, with area element $d\mu_0$ and Laplacian $\lap$ (with nonpositive spectrum). For a function $\lambda$ on $\Sph$ let $g=e^{2\lambda}g_0$, with area element $d\mu_g=e^{2\lambda}d\mu_0$, Laplacian $\lapg=e^{-2\lambda}\lap$, Gauss curvature $K=e^{-2\lambda}(1-\lap\lambda)$ and scalar curvature $R=2K$. A \emph{Robinson--Trautman metric}~\cite{RT60,RT62} with constant mass parameter $m>0$ is a Lorentzian metric
\begin{equation}\label{eq:metric}
G=-V\,du^2-2\,du\,dr+r^2g,\qquad V=K+2r\lambda_u-\frac{2m}{r},
\end{equation}
on $I\times(0,\infty)\times\Sph$, where $I\subseteq\R$ is an interval, $u\in I$ is the retarded time, and $\lambda$ is a smooth function on $I\times\Sph$. As usual, we use the remaining freedom in the coordinates to normalize the area of $g$ to $4\pi$ for all $u$. Then $G$ is a vacuum metric if and only if
\begin{equation}\label{eq:RT}
\lambda_u=\frac1{24m}\,\lapg R .
\end{equation}
This is the Calabi flow~\cite{Cal82} in dimension two, up to a constant factor in time~\cite{Tod89,Chr91}. If $g$ has constant curvature for all $u$, then $\lambda_u=0$, $K=1$, and $G$ is the Schwarzschild metric of mass $m$.

Equation~\eqref{eq:RT} is parabolic in the direction of increasing $u$. By a theorem of Chru\'sciel~\cite{Chr91}, which extends work of Rendall~\cite{Ren88} and Singleton~\cite{Sin90}, every smooth $\lambda$ given at $u=u_0$ has an evolution for all $u\ge u_0$, and $g$ converges exponentially fast to a metric of constant curvature. In the other direction a solution does not exist in general: it is real-analytic in the angles after any positive time, so there is no solution on any interval $(u_0-\eps,u_0]$ if the data at $u_0$ are smooth but not analytic~\cite[Proposition~2.1]{Chr91}. One may therefore ask which solutions exist for \emph{all} $u\in\R$. In his list of open problems~\cite[p.~259]{Bar89}, Bartnik wrote:
\begin{quote}
Show that the only solution of the vacuum Robinson--Trautman equations on $S^2\times\R$ with mass $>0$, is the Schwarzschild metric [\ldots]. Can a similar theorem for the Einstein--Maxwell RT equations be shown?
\end{quote}
(We have left out three references.) Coley's list~\cite[Problem RB45]{Col17} contains the same problem, with ``vacuum (or Einstein--Maxwell)'' in place of ``vacuum''. The purpose of this note is to show that there are other solutions.

For a solution of~\eqref{eq:RT} let
\[
\MB(u)=\frac{m}{4\pi}\int_{\Sph}e^{3\lambda}\,d\mu_0
\]
be its Bondi mass (see \cite[(4)]{CL99}). By H\"older's inequality and the normalization of the area, $\MB\ge m$. It is known that $\MB$ is a nonincreasing function of $u$~\cite{Chr91,CL99}.

\begin{theorem}\label{thm:main}
For every $m>0$ there is a smooth function $\lambda$ on $\R\times\Sph$ that satisfies~\eqref{eq:RT} and the normalization of the area for all $u\in\R$ and has the following properties.
\begin{enumerate}
\item[(i)] For every $u\le0$ the curvature of $g$ is not constant.
\item[(ii)] The vacuum metric~\eqref{eq:metric} is not the Schwarzschild metric. More precisely, for every $u_0\le0$ there is a point with $u=u_0$ no neighborhood of which is isometric to an open subset of a Schwarzschild spacetime of any mass.
\item[(iii)] As $u\to\infty$, $g$ converges exponentially fast to a metric of constant curvature.
\item[(iv)] As $u\to-\infty$, $\MB(u)$ grows at least exponentially, while $\int_{\Sph}K^2\,d\mu_g$ stays bounded.
\end{enumerate}
The function $\lambda$ can be chosen to be invariant under the rotations about an axis and under the reflection in the corresponding equator.
\end{theorem}

Because of the symmetries, the spatial part $\frac m{4\pi}\int_{\Sph}e^{3\lambda}n\,d\mu_0$ of the Bondi momentum (see \cite[(15)]{LC94}), where $n\colon\Sph\to\R^3$ is the inclusion, is zero. So the invariant mass of the Bondi momentum is $\MB$, and it tends to infinity in the past as well. In this sense the energy that the solution radiates is infinite. The problem as it is stated does not exclude this. If it is excluded, then uniqueness holds:

\begin{theorem}\label{thm:unique}
Let $m>0$ and let $\lambda$ be a smooth solution of~\eqref{eq:RT} on $(-\infty,0]\times\Sph$ with area $4\pi$. If the curvature of $g$ is not constant for some $u\le0$, then there are constants $c_1,c_2>0$ such that
\[
\MB(u)\ge c_1e^{c_2|u|}\qquad\text{for all }u\le0 .
\]
In particular, if $\MB$ is bounded for $u\le0$, then $K=1$ for all $u\le0$, and~\eqref{eq:metric} is the Schwarzschild metric of mass $m$.
\end{theorem}

\begin{remark}[The Einstein--Maxwell equations]
A vacuum metric is a solution of the Einstein--Maxwell equations with zero field. So Theorem~\ref{thm:main} also gives a solution of the Einstein--Maxwell Robinson--Trautman equations for all $u\in\R$ that is neither a Schwarzschild nor a Reissner--Nordstr\"om metric. In the version of~\cite{Col17}, the statement for the Einstein--Maxwell equations fails for a simpler reason, since the Reissner--Nordstr\"om metrics are Robinson--Trautman metrics. We do not consider solutions with nonzero charge that are not static.
\end{remark}

\begin{remark}[Ricci flow]
For the Ricci flow on $\Sph$ there is an explicit solution with nonconstant curvature on an infinite past interval, the King--Rosenau or sausage solution, and it is the only one up to the obvious symmetries~\cite{DHS12}. Bakas~\cite{Bak05} pointed out that no solution of this kind is known in closed form for the Calabi flow and called it an interesting open question to find one. The solution in Theorem~\ref{thm:main} is not explicit, and we do not know whether it is unique.
\end{remark}

\subsection*{Idea of the proof}
On metrics with the symmetries in Theorem~\ref{thm:main} we consider a functional $H\ge0$ that vanishes only for the round metric. It decreases along the flow at a rate that is bounded in terms of the initial curvature, but it is not bounded itself: it is large if the sphere has a narrow neck at the equator. So we can start with metrics for which $H$ is arbitrarily large, and it takes them an arbitrarily long time to reach the level $H=1$. We take this moment as the new time zero and pass to a limit. The functional $H$ is the restriction of a well-known functional on all metrics on $\Sph$, the Mabuchi energy (Remark~\ref{rem:mabuchi}). Theorem~\ref{thm:unique} follows from the fact that the Mabuchi energy is bounded in terms of $\log(\MB/m)$.

\section{Rotationally symmetric solutions in an area coordinate}\label{sec:profile}

With the time variable $t=u/(12m)$, equation~\eqref{eq:RT} becomes
\begin{equation}\label{eq:flow}
\lambda_t=\tfrac12\lapg R .
\end{equation}
The area is constant along the flow, since $\partial_t\,d\mu_g=2\lambda_t\,d\mu_g=\lapg R\,d\mu_g$. We write $\|\cdot\|_{H^k}$ for the Sobolev norms on $\Sph$ with respect to $g_0$. The following facts are due to Chru\'sciel.

\begin{lemma}[{\cite[Theorem~2.1 and Corollary~4.1]{Chr91}}]\label{lem:chr}
{\rm(a)} For every smooth function $\lambda_0$ on $\Sph$ with $\int e^{2\lambda_0}d\mu_0=4\pi$ there is a smooth solution $\lambda$ of~\eqref{eq:flow} on $[0,\infty)\times\Sph$ with $\lambda(0,\cdot)=\lambda_0$, and $g$ converges exponentially fast to a metric of constant curvature as $t\to\infty$.

{\rm(b)} For all $M$ and $k$ there is a constant $C(M,k)$ such that every such solution with $\|\lambda_0\|_{H^2}\le M$ satisfies $\|\lambda(t,\cdot)\|_{H^k}\le C(M,k)$ for all $t\ge1$.
\end{lemma}

Smooth solutions of~\eqref{eq:flow} are determined by their initial values. Indeed, the difference $v$ of two solutions on a compact time interval satisfies a linear equation $v_t=-e^{-4\lambda}\lap^2v+\cdots$ with smooth coefficients, where the dots stand for terms with at most three derivatives of $v$, and the usual energy estimate in $L^2$ and Gronwall's inequality give $v=0$. Hence the solution inherits the symmetries of $\lambda_0$.

From now on we consider functions $\lambda$ with area $4\pi$ that are invariant under rotations about an axis and under the reflection in the equator. Let $y\in[-1,1]$ be the height on $\Sph$ and $\varphi$ the longitude, so that $g_0=dy^2/(1-y^2)+(1-y^2)\,d\varphi^2$. A smooth function on $\Sph$ that is invariant under rotations is the same as a smooth function of $y\in[-1,1]$. Put
\begin{equation}\label{eq:x}
x(y)=\int_0^ye^{2\lambda(v)}\,dv,\qquad a(x(y))=(1-y^2)\,e^{2\lambda(y)} .
\end{equation}
Since $\lambda$ is even in $y$ and the area is $4\pi$, the map $y\mapsto x(y)$ is an odd diffeomorphism of $[-1,1]$. In the coordinates $(x,\varphi)$ we have
\[
g=\frac{dx^2}{a}+a\,d\varphi^2,\qquad d\mu_g=dx\,d\varphi,\qquad \lapg f=(af')'\ \text{ if } f=f(x),\qquad R=-a'',
\]
where primes denote derivatives with respect to $x$. The function $a$ is smooth and even on $[-1,1]$ and positive on $(-1,1)$, and
\begin{equation}\label{eq:ends}
a(\pm1)=0,\qquad a'(\pm1)=\mp2 .
\end{equation}
We call a function with these properties a \emph{profile}. The profile of $g_0$ is $B(x)=1-x^2$.

Conversely, every profile $a$ comes from a smooth function $\lambda$ on $\Sph$ as above. By~\eqref{eq:ends}, $a=B(1+Bc)$ with a smooth function $c$ on $[-1,1]$, and $1+Bc>0$. So $1/a-1/B=-c/(1+Bc)$ is smooth on $[-1,1]$, and so is the odd function $b(x)=\int_0^x(1/a-1/B)$. Let $q=\tanh b$ and
\[
y=\tanh\Bigl(\int_0^x\frac{dv}{a(v)}\Bigr)=\tanh(\artanh x+b)=\frac{x+q}{1+xq}.
\]
Then $1-y^2=(1-x^2)(1-q^2)/(1+xq)^2$, and
\[
\frac{dy}{dx}=\frac{1-y^2}{a}=\frac{1-q^2}{(1+Bc)(1+xq)^2}
\]
is smooth and positive on $[-1,1]$. So $x\mapsto y$ is a diffeomorphism of $[-1,1]$, and $e^{2\lambda}=a/(1-y^2)=dx/dy$ defines the function $\lambda$.

Now let $\lambda$ be a solution of~\eqref{eq:flow} with these symmetries, and let $a(x,t)$ be its profile at time $t$. At a fixed $y$ we have $\partial_te^{2\lambda}=e^{2\lambda}\lapg R$. By~\eqref{eq:x}, still at fixed $y$,
\[
\partial_tx=\int_0^x(aR')'\,dx=aR',\qquad \partial_t\bigl(a(x(y,t),t)\bigr)=a\,(aR')',
\]
because $R'(0)=0$. Hence $a_t=a(aR')'-a'aR'=a^2R''$, that is,
\begin{equation}\label{eq:a}
a_t=-a^2a''''\qquad\text{on }[-1,1].
\end{equation}

\section{Two functionals}

For a profile $a$ let
\[
D=\int_{-1}^1(a''+2)^2\,dx,\qquad H=\int_{-1}^1f\Bigl(\frac Ba\Bigr)dx,\qquad f(z)=z-1-\log z .
\]
The quotient $B/a$ extends to a smooth positive function on $[-1,1]$ with the value $1$ at the ends. Since $f\ge0$ vanishes only at $1$, we have $H\ge0$, with equality only for $a=B$. By~\eqref{eq:ends}, $\int a''\,dx=-4$, and therefore
\begin{equation}\label{eq:R2}
\int_{\Sph}R^2\,d\mu_g=2\pi\int_{-1}^1(a'')^2\,dx=2\pi(8+D).
\end{equation}
Let $d(x)=1-|x|$. The function $a-B$ and its derivative vanish at $\pm1$, and $(a-B)''=a''+2$. Integrating from the nearer end and using the Cauchy--Schwarz inequality, we get
\begin{equation}\label{eq:ab}
|a-B|\le\bigl(\tfrac13d^3D\bigr)^{1/2},\qquad |a'-B'|\le(dD)^{1/2},\qquad \Bigl|\frac aB-1\Bigr|\le\bigl(\tfrac13d\,D\bigr)^{1/2},
\end{equation}
where the last inequality follows from the first one and $B\ge d$.

\begin{lemma}\label{lem:mono}
Along a solution as in Section~\ref{sec:profile},
\[
\frac{dH}{dt}=-D,\qquad \frac{dD}{dt}=-2\int_{-1}^1a^2(a'''')^2\,dx .
\]
\end{lemma}

\begin{proof}
By~\eqref{eq:a}, $\partial_tf(B/a)=(1-a/B)(-Ba_t/a^2)=(B-a)a''''$. We integrate by parts twice. There are no boundary terms, because $B-a$ and $(B-a)'$ vanish at $\pm1$. So
\[
\frac{dH}{dt}=\int(B-a)''a''\,dx=-\int(a''+2)a''\,dx=-D+2\int(a''+2)\,dx=-D .
\]
Similarly, $a_t$ and $a_t'$ vanish at $\pm1$ by~\eqref{eq:ends}, so $dD/dt=2\int(a''+2)a_t''\,dx=2\int a''''a_t\,dx$, and the claim follows from~\eqref{eq:a}.
\end{proof}

\begin{lemma}\label{lem:H2}
For every $M$ there is a constant $C(M)$ such that $\|\lambda\|_{H^2}\le C(M)$ for all $\lambda$ as in~\eqref{eq:x} with $D\le M$ and $H\le M$.
\end{lemma}

\begin{proof}
We may assume $M\ge2$. In this proof $C$ denotes constants that depend only on $M$. Let $\delta=3/(4M)<\frac12$. If $d\le\delta$, then $|a/B-1|\le\frac12$ by~\eqref{eq:ab}, so
\[
\Bigl|\frac1a-\frac1B\Bigr|=\frac{|a-B|}{aB}\le\frac{2|a-B|}{B^2}\le Cd^{-1/2}.
\]
Let $J=[-1+\delta,1-\delta]$. We have $f(z)\ge\frac z2-\log2$ for all $z>0$, so $\int B/a\,dx\le2(M+2\log2)$. Since $B\ge\delta$ on $J$, it follows that $\int_J1/a\,dx\le C$. Moreover $|a'|\le L$ on $J$ with $L=2+M^{1/2}$, by~\eqref{eq:ab}. Let $h$ be the minimum of $a$ on $J$. On one side of the point where it is attained, $J$ contains an interval of length at least $\frac12$, and there $a\le h+Ls$ at distance $s$ from that point. Hence
\[
\frac1L\log\Bigl(1+\frac L{2h}\Bigr)=\int_0^{1/2}\frac{ds}{h+Ls}\le\int_J\frac{dx}a\le C,
\]
which bounds $h$ from below. Together with the bound $a\le1+(M/3)^{1/2}$ from~\eqref{eq:ab}, this shows that $C^{-1}\le a/B\le C$ on $(-1,1)$ and that $\int_{-1}^1|1/a-1/B|\,dx\le C$.

The second bound gives $|\artanh y-\artanh x|\le C$, and so $C^{-1}\le(1-x^2)/(1-y^2)\le C$, because $1-\tanh^2s=\cosh^{-2}s$. Hence $e^{2\lambda}=(a/B)\cdot(1-x^2)/(1-y^2)$ is bounded from above and from below, that is, $|\lambda|\le C$. Finally, $1-\lap\lambda=\frac12e^{2\lambda}R$ and
\[
\int_{\Sph}(e^{2\lambda}R)^2\,d\mu_0=\int_{\Sph}e^{2\lambda}R^2\,d\mu_g\le C
\]
by~\eqref{eq:R2}. So $\lap\lambda$ is bounded in $L^2$, and the elliptic estimate for $\lap$ gives the claim.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection*{Construction}
For $0<\eps<1$ let
\[
a_\eps=B\cdot\bigl(\eps+(1-\eps)x^2\bigr)=B-(1-\eps)B^2 .
\]
This is a profile. Its value at the equator $x=0$ is $\eps$, so for small $\eps$ the sphere has a narrow neck there. For its functionals $D(a_\eps)$ and $H(a_\eps)$ we have
\[
D(a_\eps)=(1-\eps)^2\int_{-1}^1\bigl((B^2)''\bigr)^2dx\le\int_{-1}^1(12x^2-4)^2\,dx=\frac{128}5=:C_0,
\]
whereas
\[
H(a_\eps)=\int_{-1}^1f\Bigl(\frac1{\eps+(1-\eps)x^2}\Bigr)dx\longrightarrow\infty\qquad(\eps\to0)
\]
by Fatou's lemma, since $\int_{-1}^1f(x^{-2})\,dx=\infty$.

Let $\lambda_\eps$ be the solution of~\eqref{eq:flow} for $t\ge0$ whose initial profile is $a_\eps$, and let $D_\eps(t)$ and $H_\eps(t)$ be its functionals. By Lemma~\ref{lem:mono}, $D_\eps$ is nonincreasing and $\int_0^\infty D_\eps\,dt\le H_\eps(0)<\infty$. So $D_\eps(t)\to0$ as $t\to\infty$, and then $H_\eps(t)\to0$ by~\eqref{eq:ab}. If $\eps$ is so small that $H_\eps(0)>1$, there is therefore a time $T_\eps>0$ with $H_\eps(T_\eps)=1$. Since $D_\eps\le C_0$,
\[
T_\eps\ge\frac{H_\eps(0)-1}{C_0}\longrightarrow\infty\qquad(\eps\to0).
\]
The function $\hat\lambda_\eps(t,\cdot)=\lambda_\eps(T_\eps+t,\cdot)$ is a solution for $t\ge-T_\eps$. Its functionals satisfy
\begin{equation}\label{eq:window}
\hat D_\eps(t)\le C_0,\qquad \hat H_\eps(t)\le1+C_0\max(0,-t),\qquad \hat H_\eps(0)=1 .
\end{equation}

Let $N$ be a positive integer. If $\eps$ is so small that $T_\eps\ge N+1$, then~\eqref{eq:window} and Lemma~\ref{lem:H2} bound $\|\hat\lambda_\eps(-N-1,\cdot)\|_{H^2}$ by a constant that does not depend on $\eps$. By Lemma~\ref{lem:chr}(b), all norms $\|\hat\lambda_\eps(t,\cdot)\|_{H^k}$ are bounded for $t\ge-N$, uniformly in $\eps$ and $t$. By~\eqref{eq:flow} the same is true for all derivatives with respect to $t$. The Arzel\`a--Ascoli theorem and a diagonal argument give a sequence $\eps_j\to0$ for which $\hat\lambda_{\eps_j}$ converges, with all derivatives and uniformly on compact subsets of $\R\times\Sph$, to a smooth solution $\lambda_*$ of~\eqref{eq:flow} on $\R\times\Sph$. It has area $4\pi$ and the required symmetries. Let $a_*$, $D_*$ and $H_*$ belong to $\lambda_*$.

We claim that $H_*(0)=1$. In terms of the variable $y$,
\begin{equation}\label{eq:Hy}
H=\int_{-1}^1f\Bigl(\frac{1-x(y)^2}{1-y^2}\,e^{-2\lambda(y)}\Bigr)e^{2\lambda(y)}\,dy ,
\end{equation}
and $(1\pm x(y))/(1\pm y)$ is the average of $e^{2\lambda}$ over the interval between $y$ and $\mp1$. So if functions $\lambda$ converge uniformly on $\Sph$, then the argument of $f$ in~\eqref{eq:Hy} converges uniformly and stays in a compact subset of $(0,\infty)$, and $H$ converges. This proves the claim. We now show that $\lambda(u,\cdot)=\lambda_*(u/(12m),\cdot)$ has the properties in Theorem~\ref{thm:main}.

\subsection*{Properties {\rm(i)} and {\rm(iii)}}
If the curvature is constant at some time $t_0\le0$, then $a_*''$ is constant at $t_0$, and~\eqref{eq:ends} gives $a_*=B$ and $H_*(t_0)=0$. Since $H_*$ is nonincreasing and nonnegative, $H_*(0)=0$, a contradiction. This proves (i), and (iii) is part of Lemma~\ref{lem:chr}(a).

\subsection*{Property {\rm(ii)}}
For the metric~\eqref{eq:metric} consider the functions
\[
I=\operatorname{Riem}_{\alpha\beta\gamma\delta}\operatorname{Riem}^{\alpha\beta\gamma\delta}=\frac{48m^2}{r^6},\qquad
J=G^{-1}(dI,dI)=\frac{36\,I^2\,V}{r^2} .
\]
The formula for $I$ is well known. In a vacuum spacetime, $I=16\operatorname{Re}(\Psi_0\Psi_4-4\Psi_1\Psi_3+3\Psi_2^2)$, where $\Psi_0,\dots,\Psi_4$ are the Newman--Penrose components of the Weyl tensor in any null tetrad. For the metric~\eqref{eq:metric} and a null tetrad that contains a multiple of $\partial_r$ as its principal null vector, $\Psi_0=\Psi_1=0$ and $\Psi_2=-m/r^3$ (see \cite[Appendix~A]{NT08}). The formula for $J$ follows from $G^{rr}=V$ and $\partial_rI=-6I/r$. In a Schwarzschild spacetime of any mass, $I$ and $J$ are functions of the area radius alone, so $dI\wedge dJ=0$. Now let $u_0\le0$. By (i) there is a point $\theta\in\Sph$ where the differential of $K(u_0,\cdot)$ is not zero. The differential of $V$ in the directions of the sphere is $dK+2r\,d\lambda_u$, and at $\theta$ this is nonzero for all $r>0$ with at most one exception. For the other values of $r$ we have $dI\wedge dJ\ne0$ at the point $(u_0,r,\theta)$, because $\partial_rI\neq0$ and $I$ depends only on $r$. Since $I$ and $J$ are invariants of the metric, this proves (ii).

\subsection*{Property {\rm(iv)}}
By~\eqref{eq:window}, $D_*\le C_0$, so $\int K^2d\mu_g=\frac14\int R^2\,d\mu_g$ is bounded by~\eqref{eq:R2}. The statement on $\MB$ follows from (i) and Theorem~\ref{thm:unique}, which is proved in the next section. This completes the proof of Theorem~\ref{thm:main}.\qed

\section{Proof of Theorem~\ref{thm:unique}}

We use the time variable $t$ of~\eqref{eq:flow} again. All integrals are over $\Sph$. Let
\[
E(t)=\int(R-2)^2\,d\mu_g=\int R^2\,d\mu_g-16\pi ,
\]
where we have used that $\int R\,d\mu_g=8\pi$. Let $S$ be the trace-free part of the second covariant derivative $\nabla^2R$ with respect to $g$. Then
\begin{equation}\label{eq:E}
\frac{dE}{dt}=-4\int|S|^2\,d\mu_g\le0 .
\end{equation}
This is well known~\cite{Cal82,LPPS84,Chr91}. To check it, note that $R_t=-R\,\lapg R-\lapg^2R$ and $\partial_t\,d\mu_g=\lapg R\,d\mu_g$, so
\[
\frac{dE}{dt}=-\int\bigl(2(\lapg R)^2+R^2\lapg R\bigr)d\mu_g=-2\int\bigl((\lapg R)^2-R\,|\nabla R|^2\bigr)d\mu_g ,
\]
while $\int|\nabla^2R|^2d\mu_g=\int\bigl((\lapg R)^2-\frac R2|\nabla R|^2\bigr)d\mu_g$ by Bochner's formula and $|S|^2=|\nabla^2R|^2-\frac12(\lapg R)^2$.

Let $\rho=e^{2\lambda}$, and let $\phi$ be the solution of $\lap\phi=\rho-1$ with $\int\phi\,d\mu_0=0$, which exists because $\int\rho\,d\mu_0=4\pi$. Put
\[
F=\int\bigl(\rho\log\rho-|\nabla_0\phi|^2\bigr)d\mu_0 ,
\]
where $\nabla_0$ is the gradient with respect to $g_0$. Up to normalization, this is the Mabuchi energy~\cite{Mab86} of $g$. It is well known that the Calabi flow decreases it at the rate $E$ (see \cite[(3.6)]{Che01}):
\begin{equation}\label{eq:F}
\frac{dF}{dt}=-E .
\end{equation}
Indeed, $\rho_t=\rho\,\lapg R=\lap R$ and $\lap\log\rho=2\lap\lambda=2-\rho R$, so
\[
\frac{dF}{dt}=\int(\log\rho+1+2\phi)\,\rho_t\,d\mu_0=\int R\,\lap(\log\rho+2\phi)\,d\mu_0=\int R\,(2\rho-\rho R)\,d\mu_0=16\pi-\int R^2\,d\mu_g .
\]
Since $\rho\,d\mu_0/(4\pi)$ is a probability measure, Jensen's inequality for the logarithm gives
\begin{equation}\label{eq:jensen}
F\le\int\rho\log\rho\,d\mu_0=2\int\rho\log\rho^{1/2}\,d\mu_0\le8\pi\log\Bigl(\frac1{4\pi}\int\rho^{3/2}\,d\mu_0\Bigr)=8\pi\log\frac{\MB}m .
\end{equation}

Now suppose that the curvature is not constant at a time $t_0\le0$. Then $E(t_0)>0$. By~\eqref{eq:E}, $E(t)\ge E(t_0)$ for $t\le t_0$, and~\eqref{eq:F} gives $F(t)\ge F(t_0)+E(t_0)(t_0-t)$. With~\eqref{eq:jensen} we get
\[
\MB\ge m\,e^{F/(8\pi)}\ge m\,e^{F(t_0)/(8\pi)}\,e^{E(t_0)(t_0-t)/(8\pi)}\qquad(t\le t_0).
\]
For $t_0\le t\le0$ we have $\MB\ge m$. This proves the first statement of Theorem~\ref{thm:unique}. If $\MB$ is bounded, then the curvature is constant for all $u\le0$, and the normalization of the area gives $K=1$. Then $\lambda_u=0$ by~\eqref{eq:RT}, and~\eqref{eq:metric} is the Schwarzschild metric.\qed

\begin{remark}\label{rem:mabuchi}
For $\lambda$ with the symmetries in Section~\ref{sec:profile} we have $F=2\pi H$. To see this, let the metric evolve by~\eqref{eq:flow}. By~\eqref{eq:R2}, $E=2\pi D$, so $F-2\pi H$ is constant in time by~\eqref{eq:F} and Lemma~\ref{lem:mono}. As $t\to\infty$, both functionals tend to $0$, since the limit metric has the same symmetries and constant curvature and is therefore $g_0$.
\end{remark}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The main part of Theorem~\ref{thm:main} has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement says the following. For every $m>0$ there is a smooth function $\lambda$ on $\R\times\Sph$, given in two stereographic charts and with the symmetries in Theorem~\ref{thm:main}, that has area $4\pi$, satisfies~\eqref{eq:RT} and $\MB\ge m$ for all $u\in\R$, and has nonconstant curvature and $\lambda_u\neq0$ somewhere at $u=0$. The metric~\eqref{eq:metric} is smooth and has zero Ricci tensor for all $u\in\R$ and $r>0$. There is an open set $U$ in one chart that contains a point with $u=0$, such that no nonempty open subset of $U$ carries a smooth map to a Schwarzschild metric of any mass that pulls that metric back to $G$. The formal statement also contains the fact that the Reissner--Nordstr\"om metrics with charge $0<|Q|<m$ solve the Einstein--Maxwell equations and are not Schwarzschild. There are no other hypotheses, and the proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal proof does not assume Chru\'sciel's theorem, and it differs from the proof given here. It also shifts the time to a moment when an unbounded quantity with a bounded rate of change reaches a fixed level, but it uses a different quantity in place of $H$. It obtains the profile as a limit of solutions of finite systems of ordinary differential equations, which discretize an integral form of~\eqref{eq:a}. The following have not been formalized: property (i) for $u<0$, property (ii) for $u_0<0$, properties (iii) and (iv), and Theorem~\ref{thm:unique}. The files are available at \url{https://coldharvest.io/run/426}.

\subsection*{Use of AI}
The mathematics in this paper that goes beyond the cited literature was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) found the solution and wrote the proof, in run 426 of ColdHarvest, a public record of AI attempts on open problems. In a separate session, the same model reviewed the proof.
\item GPT-6.3 Astra also wrote the Lean statement and the Lean proof. In separate sessions, the same model compared the formal statement with the problem.
\item Claude Opus 5.6 (Anthropic) checked the proof, shortened it by using Corollary~4.1 of~\cite{Chr91}, added a weaker form of Theorem~\ref{thm:unique}, Remark~\ref{rem:mabuchi} and the comparison with the Ricci flow, and wrote the text of this paper. GPT-6.3 Astra checked the draft and found Theorem~\ref{thm:unique} in its present form, with the proof given here.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier answer to Bartnik's question in searches through December 28, 2026, but those searches were not exhaustive. We have read \cite{Chr91}. We know \cite{Ren88} and \cite{Sin90} only from their abstracts and from later papers, and \cite{LPPS84}, as well as Schmidt's paper~\cite{Sch88}, which Bartnik also cites, only from later papers. We would be glad to hear of any work that we missed.

\end{document}